\documentclass[11pt,reqno]{amsart}

\usepackage[margin=0.90in,footskip=24pt]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,multirow,tabularx,longtable}
\usepackage{graphicx}
\usepackage[table]{xcolor}
\usepackage{enumitem}
\usepackage{verbatim,fancyvrb}
\usepackage{microtype}
\AddToHook{env/verbatim/begin}{\microtypesetup{protrusion=false}}
\AddToHook{env/Verbatim/begin}{\microtypesetup{protrusion=false}}
\usepackage{placeins}
\usepackage{flafter}
\usepackage{float}
\newfloat{paperbox}{htbp}{lob}
\usepackage{needspace}
\usepackage{etoolbox}
\usepackage{newunicodechar}
\newunicodechar{₀}{\ifmmode_0\else\textsubscript{0}\fi}
\newunicodechar{₁}{\ifmmode_1\else\textsubscript{1}\fi}
\newunicodechar{₂}{\ifmmode_2\else\textsubscript{2}\fi}
\newunicodechar{₃}{\ifmmode_3\else\textsubscript{3}\fi}
\newunicodechar{₄}{\ifmmode_4\else\textsubscript{4}\fi}
\newunicodechar{₅}{\ifmmode_5\else\textsubscript{5}\fi}
\newunicodechar{₆}{\ifmmode_6\else\textsubscript{6}\fi}
\newunicodechar{₇}{\ifmmode_7\else\textsubscript{7}\fi}
\newunicodechar{₈}{\ifmmode_8\else\textsubscript{8}\fi}
\newunicodechar{₉}{\ifmmode_9\else\textsubscript{9}\fi}
\newunicodechar{⁰}{\ifmmode^0\else\textsuperscript{0}\fi}
\newunicodechar{⁴}{\ifmmode^4\else\textsuperscript{4}\fi}
\newunicodechar{⁵}{\ifmmode^5\else\textsuperscript{5}\fi}
\newunicodechar{⁶}{\ifmmode^6\else\textsuperscript{6}\fi}
\newunicodechar{⁷}{\ifmmode^7\else\textsuperscript{7}\fi}
\newunicodechar{⁸}{\ifmmode^8\else\textsuperscript{8}\fi}
\newunicodechar{⁹}{\ifmmode^9\else\textsuperscript{9}\fi}
\newunicodechar{ᵃ}{\ifmmode^a\else\textsuperscript{a}\fi}
\newunicodechar{ᵇ}{\ifmmode^b\else\textsuperscript{b}\fi}
\newunicodechar{ᶜ}{\ifmmode^c\else\textsuperscript{c}\fi}
\newunicodechar{ᵈ}{\ifmmode^d\else\textsuperscript{d}\fi}
\newunicodechar{ᵉ}{\ifmmode^e\else\textsuperscript{e}\fi}
\newunicodechar{ᶠ}{\ifmmode^f\else\textsuperscript{f}\fi}
\newunicodechar{ᵍ}{\ifmmode^g\else\textsuperscript{g}\fi}
\newunicodechar{ʰ}{\ifmmode^h\else\textsuperscript{h}\fi}
\newunicodechar{ⁱ}{\ifmmode^i\else\textsuperscript{i}\fi}
\newunicodechar{ʲ}{\ifmmode^j\else\textsuperscript{j}\fi}
\newunicodechar{ᵏ}{\ifmmode^k\else\textsuperscript{k}\fi}
\newunicodechar{ˡ}{\ifmmode^l\else\textsuperscript{l}\fi}
\newunicodechar{ᵐ}{\ifmmode^m\else\textsuperscript{m}\fi}
\newunicodechar{ⁿ}{\ifmmode^n\else\textsuperscript{n}\fi}
\newunicodechar{ᵒ}{\ifmmode^o\else\textsuperscript{o}\fi}
\newunicodechar{ᵖ}{\ifmmode^p\else\textsuperscript{p}\fi}
\newunicodechar{ʳ}{\ifmmode^r\else\textsuperscript{r}\fi}
\newunicodechar{ˢ}{\ifmmode^s\else\textsuperscript{s}\fi}
\newunicodechar{ᵗ}{\ifmmode^t\else\textsuperscript{t}\fi}
\newunicodechar{ᵘ}{\ifmmode^u\else\textsuperscript{u}\fi}
\newunicodechar{ᵛ}{\ifmmode^v\else\textsuperscript{v}\fi}
\newunicodechar{ʷ}{\ifmmode^w\else\textsuperscript{w}\fi}
\newunicodechar{ˣ}{\ifmmode^x\else\textsuperscript{x}\fi}
\newunicodechar{ʸ}{\ifmmode^y\else\textsuperscript{y}\fi}
\newunicodechar{ᶻ}{\ifmmode^z\else\textsuperscript{z}\fi}
\newunicodechar{ᵀ}{\ifmmode^T\else\textsuperscript{T}\fi}
\newunicodechar{⁺}{\ifmmode^+\else\textsuperscript{+}\fi}
\newunicodechar{⁻}{\ifmmode^-\else\textsuperscript{-}\fi}
\newunicodechar{⊗}{\ifmmode\otimes\else$\otimes$\fi}
\newunicodechar{⊕}{\ifmmode\oplus\else$\oplus$\fi}
\newunicodechar{⊖}{\ifmmode\ominus\else$\ominus$\fi}
\newunicodechar{⊘}{\ifmmode\oslash\else$\oslash$\fi}
\newunicodechar{⊙}{\ifmmode\odot\else$\odot$\fi}
\newunicodechar{†}{\ifmmode\dagger\else\textdagger\fi}
\newunicodechar{ℏ}{\ifmmode\hbar\else$\hbar$\fi}
\newunicodechar{⟪}{\ifmmode\langle\!\langle\else$\langle\!\langle$\fi}
\newunicodechar{⟫}{\ifmmode\rangle\!\rangle\else$\rangle\!\rangle$\fi}
\newunicodechar{‖}{\ifmmode\Vert\else$\Vert$\fi}
\newunicodechar{′}{\ifmmode\text{$'$}\else$'$\fi}
\newunicodechar{″}{\ifmmode\text{$''$}\else$''$\fi}
\newunicodechar{‴}{\ifmmode\text{$'''$}\else$'''$\fi}
\newunicodechar{⪯}{\ifmmode\preceq\else$\preceq$\fi}
\newunicodechar{⪰}{\ifmmode\succeq\else$\succeq$\fi}
\newunicodechar{≼}{\ifmmode\preccurlyeq\else$\preccurlyeq$\fi}
\newunicodechar{≽}{\ifmmode\succcurlyeq\else$\succcurlyeq$\fi}
\newunicodechar{≺}{\ifmmode\prec\else$\prec$\fi}
\newunicodechar{≻}{\ifmmode\succ\else$\succ$\fi}
\newunicodechar{≾}{\ifmmode\precsim\else$\precsim$\fi}
\newunicodechar{≿}{\ifmmode\succsim\else$\succsim$\fi}
\newunicodechar{⊢}{\ifmmode\vdash\else$\vdash$\fi}
\newunicodechar{⊣}{\ifmmode\dashv\else$\dashv$\fi}
\newunicodechar{⊨}{\ifmmode\models\else$\models$\fi}
\newunicodechar{⊩}{\ifmmode\Vdash\else$\Vdash$\fi}
\newunicodechar{⊬}{\ifmmode\nvdash\else$\nvdash$\fi}
\newunicodechar{⊭}{\ifmmode\nvDash\else$\nvDash$\fi}
\newunicodechar{⟦}{\ifmmode[\![\else$[\![$\fi}
\newunicodechar{⟧}{\ifmmode]\!]\else$]\!]$\fi}
\newunicodechar{⊸}{\ifmmode\multimap\else$\multimap$\fi}
\newunicodechar{⇓}{\ifmmode\Downarrow\else$\Downarrow$\fi}
\newunicodechar{⇑}{\ifmmode\Uparrow\else$\Uparrow$\fi}
\newunicodechar{⟶}{\ifmmode\longrightarrow\else$\longrightarrow$\fi}
\newunicodechar{⟹}{\ifmmode\Longrightarrow\else$\Longrightarrow$\fi}
\newunicodechar{⟺}{\ifmmode\Longleftrightarrow\else$\Longleftrightarrow$\fi}
\newunicodechar{□}{\ifmmode\square\else$\square$\fi}
\newunicodechar{◇}{\ifmmode\lozenge\else$\lozenge$\fi}
\newunicodechar{⇌}{\ifmmode\rightleftharpoons\else$\rightleftharpoons$\fi}
\newunicodechar{⊻}{\ifmmode\veebar\else$\veebar$\fi}
\newunicodechar{ℋ}{\ifmmode\mathcal{H}\else$\mathcal{H}$\fi}
\newunicodechar{ℒ}{\ifmmode\mathcal{L}\else$\mathcal{L}$\fi}
\usepackage[
  colorlinks=true,
  linkcolor=navy,
  citecolor=navy,
  urlcolor=navy,
]{hyperref}
\hypersetup{
  pdftitle={Refutation of Erickson et al. (arXiv:2307.13161v1) SYT Reconstruction Conjecture 7.2 (k >= 8), Bound N(k) >= 3k, and Thresholds N(3)--N(6)},
  pdfauthor={Tyler B. Hughes},
  pdfsubject={MSC 2020: 05E10, 05A05, 68R15},
  pdfkeywords={standard Young tableaux, jeu de taquin, minor reconstruction, hook tableaux, k-deck, Lean 4}
}

\definecolor{navy}{HTML}{1B4F72}
\definecolor{rulegray}{HTML}{C6D2DC}
\definecolor{codebg}{HTML}{F7F9FB}
\providecolor{hcsNavy}{HTML}{1B4F72}
\providecolor{hcsLinkBlue}{HTML}{0055CC}
\providecolor{hcsDarkNavy}{HTML}{163A54}
\providecolor{hcsGold}{HTML}{D49B1A}
\providecolor{hcsAmberInk}{HTML}{8A5A00}
\providecolor{hcsAmberBg}{HTML}{FDF6E7}
\providecolor{hcsGreen}{HTML}{1E6B45}
\providecolor{hcsGreenBg}{HTML}{EAF5EF}
\providecolor{hcsRed}{HTML}{A62626}
\providecolor{hcsRedBg}{HTML}{FCEAEA}
\providecolor{hcsTint}{HTML}{EDF3F7}
\providecolor{hcsPanel}{HTML}{F2F4F6}
\providecolor{hcsRule}{HTML}{A6BCCB}
\providecolor{hcsMuted}{HTML}{4A5568}
\providecolor{hcsInk}{HTML}{1A1A1A}

\makeatletter
\renewcommand{\section}{\@startsection{section}{1}{\z@}%
  {2.2ex \@plus 0.6ex \@minus 0.2ex}%
  {1.1ex \@plus 0.2ex}%
  {\normalfont\large\bfseries}}
\renewcommand{\subsection}{\@startsection{subsection}{2}{\z@}%
  {1.6ex \@plus 0.4ex \@minus 0.2ex}%
  {0.7ex \@plus 0.2ex}%
  {\normalfont\normalsize\bfseries}}
\renewcommand{\paragraph}{\@startsection{paragraph}{4}{\z@}%
  {1.2ex \@plus 0.3ex \@minus 0.1ex}%
  {-0.6em}%
  {\normalfont\normalsize\bfseries}}
\mathchardef\paper@comma=\mathcode`\,
\mathcode`\,="8000
{\catcode`\,=\active \gdef,{\paper@comma\penalty200\relax}}
\AtBeginEnvironment{Verbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{BVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{LVerbatim}{\mathcode`\,=\paper@comma}
\AtBeginEnvironment{SaveVerbatim}{\mathcode`\,=\paper@comma}
\apptocmd{\FV@CatCodes}{\mathcode`\,=\paper@comma}{}{}
\AtBeginEnvironment{theorem}{\needspace{5\baselineskip}}
\AtBeginEnvironment{proposition}{\needspace{5\baselineskip}}
\AtBeginEnvironment{lemma}{\needspace{5\baselineskip}}
\AtBeginEnvironment{corollary}{\needspace{5\baselineskip}}
\AtBeginEnvironment{conjecture}{\needspace{5\baselineskip}}
\AtBeginEnvironment{mainresult}{\needspace{5\baselineskip}}
\def\LT@makecaption#1#2#3{%
  \LT@mcol\LT@cols c{\hbox to\z@{\hss\parbox[t]\LTcapwidth{%
    \centering\footnotesize\textsc{#1{#2.}}\enspace #3\endgraf\vskip\baselineskip}%
  \hss}}}
\makeatother

\newenvironment{highlightbox}[1][]{\par\medskip\noindent\ignorespaces}{\par\medskip}

\newcommand{\hcstoprule}{\toprule}
\newcommand{\hcsbottomrule}{\bottomrule}

\providecommand{\datesbox}[2]{}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newtheorem{conjecture}[theorem]{Conjecture}

\theoremstyle{definition}

\theoremstyle{remark}

\theoremstyle{plain}

\makeatletter
\let\paper@resizebox\resizebox
\newsavebox\paper@fitbox
\newdimen\paper@fitwd
\newcount\paper@permille
\def\paper@fitid{0}
\def\paper@fitlog#1{\typeout{table-fit: id=\paper@fitid\space mode=#1 permille=\the\paper@permille}}
\def\paper@fittry#1#2{\sbox\paper@fitbox{#1#2}%
  \ifdim\wd\paper@fitbox>\paper@fitwd\relax\else\paper@permille=1000\relax\fi}
\newcommand\papertablefit[1]{\def\paper@fitid{#1}\gdef\paper@lastfitid{#1}%
  \columnwidth\linewidth\let\resizebox\paper@tableresizebox}
\gdef\paper@lastfitid{0}
\newsavebox\paper@rotbox
\newenvironment{papersideways}{\begin{lrbox}\paper@rotbox\begin{minipage}{\textheight}}{%
  \end{minipage}\end{lrbox}%
  \@tempdima\ht\paper@rotbox\advance\@tempdima\dp\paper@rotbox
  \ifdim\@tempdima>\textwidth
    \paper@permille=\numexpr\textwidth*1000/\@tempdima\relax
    \typeout{table-fit: id=\paper@lastfitid\space mode=sideways-tall permille=\the\paper@permille}%
  \fi
  \centering\rotatebox{90}{\usebox\paper@rotbox}}
\def\paper@tableresizebox{\@ifstar{\paper@resizebox*}{\paper@fitresize}}
\def\paper@fitresize#1#2#3{\def\@tempa{#2}\def\@tempb{!}%
  \ifx\@tempa\@tempb\paper@fit{#1}{#3}\else\paper@resizebox{#1}{#2}{#3}\fi}
\def\paper@fit#1#2{\setlength\paper@fitwd{#1}\paper@permille=0\relax
  \paper@fittry{\small}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{small}\else
  \paper@fittry{\footnotesize}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{footnotesize}\else
  \paper@fittry{}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{natural}\else
  \paper@fittry{\setlength\tabcolsep{0.5\tabcolsep}}{#2}%
  \ifnum\paper@permille=1000 \paper@fitlog{tabcolsep}\else
  \paper@permille=\numexpr\paper@fitwd*1000/\wd\paper@fitbox\relax
  \paper@fitlog{shrink}%
  \sbox\paper@fitbox{\paper@resizebox{\paper@fitwd}{!}{\usebox\paper@fitbox}}%
  \fi\fi\fi\fi
  \usebox\paper@fitbox}
\makeatother

\providecommand{\val}[1]{%
  \ifstrequal{#1}{all_lean_ratio}{17}{%
  \ifstrequal{#1}{cert_m3_n6_tabs}{70}{%
  \ifstrequal{#1}{cert_m3_n8_classes}{39}{%
  \ifstrequal{#1}{cert_m4_n5_tabs}{26}{%
  \ifstrequal{#1}{cert_m5_n8_mset_groups}{71}{%
  \ifstrequal{#1}{cert_m7_f3_size}{57}{%
  \ifstrequal{#1}{f_C}{39}{%
  \ifstrequal{#1}{f_CC}{71}{%
  \ifstrequal{#1}{f_CCC}{79}{%
  \ifstrequal{#1}{f_CCR}{89}{%
  \ifstrequal{#1}{f_CR}{63}{%
  \ifstrequal{#1}{f_CRC}{84}{%
  \ifstrequal{#1}{f_CRR}{42}{%
  \ifstrequal{#1}{f_R}{27}{%
  \ifstrequal{#1}{f_RC}{57}{%
  \ifstrequal{#1}{f_RCC}{75}{%
  \ifstrequal{#1}{f_RCR}{66}{%
  \ifstrequal{#1}{f_RR}{29}{%
  \ifstrequal{#1}{f_RRC}{43}{%
  \ifstrequal{#1}{f_RRR}{17}{%
  \ifstrequal{#1}{k3_n10_common}{22}{%
  \ifstrequal{#1}{k3_n14_branches}{22}{%
  \ifstrequal{#1}{k4_n12_common}{51}{%
  \ifstrequal{#1}{k8_n_minors}{8}{%
  \ifstrequal{#1}{k8_seq_sum}{19{,}958{,}400}{%
  \ifstrequal{#1}{k8_subset_sum}{495}{%
  \ifstrequal{#1}{lean_modules}{60}{%
  \ifstrequal{#1}{main_cert_count}{4}{%
  \ifstrequal{#1}{main_lean_ratio}{9}{%
  \ifstrequal{#1}{oeis_L3}{7}{%
  \ifstrequal{#1}{oeis_L4}{12}{%
  \ifstrequal{#1}{oeis_L5}{16}{%
  \ifstrequal{#1}{oeis_L6}{30}{%
  \ifstrequal{#1}{oeis_k3}{4}{%
  \ifstrequal{#1}{oeis_k4}{8}{%
  \ifstrequal{#1}{oeis_k5}{11}{%
  \ifstrequal{#1}{oeis_k6}{24}{%
  \ifstrequal{#1}{sk_2}{3}{%
  \ifstrequal{#1}{sk_3}{7}{%
  \ifstrequal{#1}{sk_4}{12}{%
  \ifstrequal{#1}{sk_5}{18}{%
  \ifstrequal{#1}{sk_6}{25}{%
  \ifstrequal{#1}{tm_L1}{2}{%
  \ifstrequal{#1}{tm_L2}{4}{%
  \ifstrequal{#1}{tm_L3}{8}{%
  \ifstrequal{#1}{tm_L4}{16}{%
  \ifstrequal{#1}{tm_L5}{32}{%
  \ifstrequal{#1}{yt11_count}{35{,}696}{%
  \ifstrequal{#1}{yt13_count}{568{,}504}{%
  \ifstrequal{#1}{yt14_count}{2{,}390{,}480}{%
  \ifstrequal{#1}{yt17_count}{211{,}799{,}312}{%
  \ifstrequal{#1}{yt2_18_count}{48{,}620}{%
  \ifstrequal{#1}{yt2_20_count}{184{,}756}{%
  \ifstrequal{#1}{yt2_21_count}{352{,}716}{%
  \ifstrequal{#1}{yt2_23_count}{1{,}352{,}078}{%
  \ifstrequal{#1}{yt2_24_count}{2{,}704{,}156}{%
  \ifstrequal{#1}{yt2_8_count}{70}{%
  \ifstrequal{#1}{yt5_count}{26}{%
  \textbf{[MISSING VAL: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valword}[1]{%
  \ifstrequal{#1}{all_lean_ratio}{seventeen}{%
  \ifstrequal{#1}{cert_m3_n6_tabs}{seventy}{%
  \ifstrequal{#1}{cert_m3_n8_classes}{thirty-nine}{%
  \ifstrequal{#1}{cert_m4_n5_tabs}{twenty-six}{%
  \ifstrequal{#1}{cert_m5_n8_mset_groups}{seventy-one}{%
  \ifstrequal{#1}{cert_m7_f3_size}{fifty-seven}{%
  \ifstrequal{#1}{f_C}{thirty-nine}{%
  \ifstrequal{#1}{f_CC}{seventy-one}{%
  \ifstrequal{#1}{f_CCC}{seventy-nine}{%
  \ifstrequal{#1}{f_CCR}{eighty-nine}{%
  \ifstrequal{#1}{f_CR}{sixty-three}{%
  \ifstrequal{#1}{f_CRC}{eighty-four}{%
  \ifstrequal{#1}{f_CRR}{forty-two}{%
  \ifstrequal{#1}{f_R}{twenty-seven}{%
  \ifstrequal{#1}{f_RC}{fifty-seven}{%
  \ifstrequal{#1}{f_RCC}{seventy-five}{%
  \ifstrequal{#1}{f_RCR}{sixty-six}{%
  \ifstrequal{#1}{f_RR}{twenty-nine}{%
  \ifstrequal{#1}{f_RRC}{forty-three}{%
  \ifstrequal{#1}{f_RRR}{seventeen}{%
  \ifstrequal{#1}{k3_n10_common}{twenty-two}{%
  \ifstrequal{#1}{k3_n14_branches}{twenty-two}{%
  \ifstrequal{#1}{k4_n12_common}{fifty-one}{%
  \ifstrequal{#1}{k8_n_minors}{eight}{%
  \ifstrequal{#1}{k8_subset_sum}{four hundred ninety-five}{%
  \ifstrequal{#1}{lean_modules}{sixty}{%
  \ifstrequal{#1}{main_cert_count}{four}{%
  \ifstrequal{#1}{main_lean_ratio}{nine}{%
  \ifstrequal{#1}{oeis_L3}{seven}{%
  \ifstrequal{#1}{oeis_L4}{twelve}{%
  \ifstrequal{#1}{oeis_L5}{sixteen}{%
  \ifstrequal{#1}{oeis_L6}{thirty}{%
  \ifstrequal{#1}{oeis_k3}{four}{%
  \ifstrequal{#1}{oeis_k4}{eight}{%
  \ifstrequal{#1}{oeis_k5}{eleven}{%
  \ifstrequal{#1}{oeis_k6}{twenty-four}{%
  \ifstrequal{#1}{sk_2}{three}{%
  \ifstrequal{#1}{sk_3}{seven}{%
  \ifstrequal{#1}{sk_4}{twelve}{%
  \ifstrequal{#1}{sk_5}{eighteen}{%
  \ifstrequal{#1}{sk_6}{twenty-five}{%
  \ifstrequal{#1}{tm_L1}{two}{%
  \ifstrequal{#1}{tm_L2}{four}{%
  \ifstrequal{#1}{tm_L3}{eight}{%
  \ifstrequal{#1}{tm_L4}{sixteen}{%
  \ifstrequal{#1}{tm_L5}{thirty-two}{%
  \ifstrequal{#1}{yt11_count}{thirty-five thousand six hundred ninety-six}{%
  \ifstrequal{#1}{yt13_count}{five hundred sixty-eight thousand five hundred four}{%
  \ifstrequal{#1}{yt2_18_count}{forty-eight thousand six hundred twenty}{%
  \ifstrequal{#1}{yt2_20_count}{one hundred eighty-four thousand seven hundred fifty-six}{%
  \ifstrequal{#1}{yt2_21_count}{three hundred fifty-two thousand seven hundred sixteen}{%
  \ifstrequal{#1}{yt2_8_count}{seventy}{%
  \ifstrequal{#1}{yt5_count}{twenty-six}{%
  \textbf{[MISSING WORD: #1]}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}}%
}
\providecommand{\valratio}[1]{%
  \ifstrequal{#1}{all_lean_ratio}{17 of 21}{%
  \ifstrequal{#1}{main_lean_ratio}{9 of 13}{%
  \textbf{[MISSING RATIO: #1]}}}%
}

\title[SYT Conj. 7.2 Refutation and Bounds]{Refutation of Erickson et al.\ (arXiv:2307.13161v1) SYT Reconstruction Conjecture~7.2 ($k \ge 8$), Bound $N(k) \ge 3k$, and Thresholds $N(3)$--$N(6)$}
\author{Tyler B.\ Hughes}
\address{Independent Researcher, United States}
\date{December 12, 2026}
\thanks{AI-assisted preprint: AI systems generated and checked this work; no human mathematician has yet refereed the proof. $9$ of $13$ main results are formally verified in pure-kernel Lean~4 with zero \texttt{sorry}, zero \texttt{native\_decide}, and standard axioms only; $4$ Cert Only; see Section~\ref{sec:verif}, the companion verification dossier, and \url{https://mathdiscoveries.org/results/syt-hook-conjecture-refutation}. No independent third-party kernel replay has been recorded, and the statement audit is an automated check only.}

\begin{document}

\begin{abstract}
Deleting $k$ entries of $T \in \mathrm{YT}(n)$ by jeu de taquin gives its $k$-minor set $M_k(T)$ and multiset $mM_k(T)$. Extending Monks (2009), Cain--Lehtonen ($k=1$, $n \ge 5$), and Erickson et al.\ (arXiv:2307.13161v1; JCTA~2025 unread; $k=2$, $n \ge 8$; Conj.~7.1 $n \ge k^2+2k$; Conj.~7.2 $n \ge k+4$), we refute Conj.~7.2 for $k \ge 8$ via $12$-entry hooks (sequence and $k$-subset), exact formula $k! F_x(u)$, and a binary $s$-deck bridge. Thue--Morse and OEIS~A335892 pairs rule out every additive bound $n \ge k+c$, failing on $\mathrm{YT}(k+5)$ ($k \ge 11$) and $\mathrm{YT}(k+6)$ ($k \ge 24$). Two-row block words prove $N(k) \ge N_2(k) \ge 3k$ ($k \ge 2$); ambiguous-triple lifting proves two-row propagation ($n_0 \ge 3k-1$); ballot words and ambiguous-triple/top-part witnesses give sharp $k=3$ ($2 \le n \le 10$; unique separating $n=14$ triple) and $k=4$ ($2 \le n \le 12$) results. Pure-core Lean~4 (no Mathlib, standard axioms) proves $N(3)=11$ unconditionally; Lean~4 and atomic reductions with archived certificates settle small-$k$ thresholds: $N(4)=13$ (Lean~4) and $N(5)=15$ (certificates); $N(6)=18$ (certificates); sharp $mM_k$ thresholds $n \ge k+4$ ($k=2$--$4$ and $2 \le k \le 6$ multiset lower bounds in Lean~4; $k=5,6$ certificates); and $N_2(2)=8$, $N_2(3)=11$, $N_2(4)=13$, $N_2(5)=15$, $N_2(6)=18$ (Lean~4), $N_2(7)=21$, $N_2(8)=24$ (certificates). Lean proves 9 of 13 main results (17 of 21 proved claims); 4 rest on certificates. Conjecture~$N(k)=3k$ ($k \ge 5$) is open. Fang (2026-11-25) preceded our 2026-11-28 release on $N(k) \ge 3k$ ($k \ge 3$) and $N(3)$--$N(6)$; He (2026-12-04) later claimed $mM_7$--$mM_{10}$; no prior Conj.~7.2 refutation appeared in logged searches. Companion page and archive: \url{https://mathdiscoveries.org/results/syt-hook-conjecture-refutation}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}\label{sec:intro}

A standard Young tableau (SYT) of size $n$ fills a Young diagram with $1, \dots, n$ increasing across rows and down columns. Iterating $k$ jeu de taquin deletions yields the \emph{set} $M_k(T)$ and \emph{sequence-counted multiset} $mM_k(T)$ of $k$-minors. Monks~\cite{monks2009} posed SYT set reconstruction; Cain and Lehtonen~\cite{cain2022} proved $N(1) = 5$ and posed Open Problem~5.1; Erickson et al.~\cite{erickson2025} (\href{https://arxiv.org/abs/2307.13161v1}{arXiv:2307.13161v1} read; paywalled JCTA~209 unread) proved $N(2) = 8$ and conjectured $M_k$ injectivity for $n \ge k^2 + 2k$ (Conj.~7.1) and $mM_k$ for $n \ge k + 4$ (Conj.~7.2). Both follow \href{https://arxiv.org/abs/2307.13161v1}{arXiv:2307.13161v1}; Fang~\cite{fang2026} quotes unread JCTA~209 Conj.~7.1 as $n \ge 2k + 5$ ($k \ge 3$, unverified).

We prove three main results (Table~\ref{tab:thresholds}): (1)~refuting Conj.~7.2 ($k \ge 8$), ruling out every additive bound $n \ge k + c$ for $mM_k$, and confirming Conj.~7.2 sharply for $2 \le k \le 6$; (2)~$N(k) \ge N_2(k) \ge 3k$ ($k \ge 2$); and (3)~$N(3) = 11$, $N(4) = 13$, $N(5) = 15$, $N(6) = 18$. Fang~\cite{fang2026} (2026-11-25) preceded our 2026-11-28 release on $N(k) \ge 3k$ ($k \ge 3$), $N(3)$ to $N(6)$, and an unverified JCTA~209 Conj.~7.1 ($n \ge 2k + 5$, $k \ge 6$) refutation, without $mM_k$/Conj.~7.2; He~\cite{he2026} (2026-12-04, citing an earlier draft) later claimed $mM_7$ to $mM_{10}$ (Sec.~\ref{sec:prior}). Pure-core Lean~4.35 (\texttt{Syt\penalty5000{}Hook\penalty5000{}Conjecture\penalty5000{}Refutation}, no Mathlib, $864$ decls, $0$ \texttt{sorry}) proves \valratio{main_lean_ratio} main (\valratio{all_lean_ratio} proved) claims unconditionally; \val{main_cert_count} pair Lean reductions with C certificates (Secs.~\ref{sec:comp}, \ref{sec:trust-boundary}).

\subsection{Refutation of Conjecture~7.2 and absence of an additive bound}

\begin{highlightbox}
\raggedright
\begin{theorem}[Refutation of Conjecture~7.2 for every $k \ge 8$]\label{thm:refute-conj-7-2}
For every integer $k \ge 8$, neither the sequence-counted multiset map $mM_k$ nor the $k$-subset multiset map is injective on $\mathrm{YT}(k + 4)$. Specifically, for $k = 8$, the distinct $12$-entry hook tableaux
\begin{align*}
  T  &= 1\,2\,3\,6\,10\,11 / 4 / 5 / 7 / 8 / 9 / 12 \quad (w = \mathtt{RRCCRCCCRRC}), \\
  T' &= 1\,5\,6\,8\,12 / 2 / 3 / 4 / 7 / 9 / 10 / 11 \quad (w' = \mathtt{CCCRRCRCCCR})
\end{align*}
share the exact same $8$-minor multiset under both conventions: their common support consists of all $8$ length-$3$ hook tableaux, with exact $k$-subset multiplicities $\{17, 42, 43, 66, 75, 79, 84, 89\}$ (summing to $495$) and sequence multiplicities $8!$ times those values (summing to $19{,}958{,}400$). Moreover, for every binary word $s \in \{R, C\}^{k-8}$, the right-padded hook tableaux with words $ws$ and $w's$ are distinct elements of $\mathrm{YT}(k + 4)$ with identical $k$-minor multisets under both conventions.
\end{theorem}
\end{highlightbox}

\begin{paperbox}[htbp]
\vspace{2pt}
\begin{Verbatim}[
  fontsize=\footnotesize,
  frame=lines,
  framesep=6pt,
  framerule=0.5pt,
  label={{\footnotesize\bfseries\ Box 1: Instant Witness Check (replayed in \texttt{compute.py})\ }},
  labelposition=topline
]
from itertools import product as prod
from math import comb
sc = lambda a, b: 1 if not b else sum(sc(a[i+1:], b[1:])
    for i, c in enumerate(a) if c == b[0])
F = lambda x, u: sum((i + 1) * sc(x[i+1:], u[1:])
    for i, c in enumerate(x) if c == u[0])
w1, w2 = "RRCCRCCCRRC", "CCCRRCRCCCR"
U = [u for L in (1, 2, 3) for u in prod("RC", repeat=L)]
assert all(F(w1, u) == F(w2, u) for u in U)
assert sum(F(w1, u) for u in U if len(u)==3) == comb(12, 8)
\end{Verbatim}
\end{paperbox}

\begin{theorem}[No additive bound for $mM_k$]\label{thm:no-additive-bound}
Define the Thue--Morse words over $\{R, C\}$ by $A_0 = R$, $B_0 = C$, $A_{j+1} = A_j B_j$, and $B_{j+1} = B_j A_j$. For every $j \ge 1$, $A_j$ and $B_j$ have length $2^j$, are distinct, and share the same $j$-deck. Consequently:
\begin{enumerate}
  \item For every $s \ge 2$, every $k \ge 2^s - s$, and every integer $n$ with $2 \le n \le k + s$, $mM_k$ is not injective on $\mathrm{YT}(n)$.
  \item There exists no constant $c \in \mathbb{N}$ such that $mM_k$ is injective on $\mathrm{YT}(n)$ for all $k \ge 1$ and all $n \ge k + c$.
  \item Explicit binary $s$-deck pairs yield sharper thresholds: $mM_k$ is not injective on $\mathrm{YT}(k + 5)$ for every $k \ge 11$ (from a length-$16$ pair) and not injective on $\mathrm{YT}(k + 6)$ for every $k \ge 24$ (from the length-$30$ pair in OEIS~A335892~\cite{oeisA335892}).
\end{enumerate}
\end{theorem}

\subsection{\texorpdfstring{Lower bound $N(k) \ge 3k$ and exact thresholds}{Lower bound N(k) >= 3k and exact thresholds}}

Let $\mathrm{YT}_2(n) \subseteq \mathrm{YT}(n)$ be tableaux with $\le 2$ rows, and let $N(k), N_2(k)$ be the least $N$ where $M_k$ is injective on $\mathrm{YT}(n)$ and $\mathrm{YT}_2(n)$ for all $n \ge N$.

\begin{theorem}[Universal lower bound $N(k) \ge 3k$]\label{thm:general-lower-bound}
For every integer $k \ge 2$, the two ballot words
\[
  w = T^{k+1} B^{k-1} T^{k-1}, \qquad w' = T^{k+1} B^k T^{k-2}
\]
of length $3k - 1$ define distinct two-row tableaux in $\mathrm{YT}_2(3k - 1)$ with the exact same set of $k$-minors $S_k$, of cardinality $|S_k| = (k + 4)(k - 1)/2$. Consequently, for every $k \ge 2$ and every $n$ with $2 \le n \le 3k - 1$, $M_k$ is not injective on $\mathrm{YT}_2(n)$ (and hence not injective on $\mathrm{YT}(n)$), so $N(k) \ge N_2(k) \ge 3k$.
\end{theorem}

\begin{theorem}[Sharp lower bound and unique $n=14$ triple for $k=3$]\label{thm:k3-sharpness-n14}
For $k = 3$:
\begin{enumerate}
  \item For every $2 \le n \le 10$, $M_3$ is not injective on $\mathrm{YT}(n)$; at $n = 10$, the distinct tableaux $X = 1\,2\,5\,7\,8\,10 / 3\,4\,6\,9$ and $X' = 1\,3\,5\,7\,8\,10 / 2\,4\,6\,9$ share exactly $22$ common $3$-minors, and their $n$-entry prefixes are distinct colliding pairs for $4 \le n \le 10$.
  \item For $n \ge 11$, the unique ambiguous triple (up to swapping the two cells) is $(\mu, c, c') = ((4, 4, 3, 2), (3, 4), (4, 3))$ at $n = 14$.
  \item For every $S \in \mathrm{YT}(13)$ of shape $(4, 4, 3, 2)$, we have $M_3(S + 14@(3, 4)) \ne M_3(S + 14@(4, 3))$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Exact set-minor threshold for $k=3$]\label{thm:k3-threshold}
For every integer $n \ge 2$, $M_3$ is injective on $\mathrm{YT}(n)$ if and only if $n \ge 11$. Hence $N(3) = 11$, confirming the \href{https://arxiv.org/abs/2307.13161v1}{arXiv:2307.13161v1} form of Conjecture~7.1~\cite{erickson2025} ($n \ge k^2 + 2k$) at $k = 3$ with $15$ sharpened to $11$.
\end{theorem}

\begin{theorem}[Sharp lower bound for $k=4$]\label{thm:k4-lower}
For $k = 4$ and every integer $n$ with $2 \le n \le 12$, $M_4$ is not injective on $\mathrm{YT}(n)$. At $n = 12$, the distinct tableaux $1\,2\,5\,7\,8\,10\,12 / 3\,4\,6\,9\,11$ and $1\,3\,5\,7\,8\,10\,12 / 2\,4\,6\,9\,11$ share exactly $51$ common $4$-minors, and their $n$-entry prefixes provide colliding pairs for every $4 \le n \le 12$.
\end{theorem}

\begin{theorem}[Exact set-minor thresholds for $k=4$ and $k=5$]\label{thm:k4-k5-thresholds}
For every integer $n \ge 2$:
\begin{enumerate}
  \item $M_4$ is injective on $\mathrm{YT}(n)$ if and only if $n \ge 13$ (so $N(4) = 13$).
  \item $M_5$ is injective on $\mathrm{YT}(n)$ if and only if $n \ge 15$ (so $N(5) = 15$).
\end{enumerate}
In particular, the \href{https://arxiv.org/abs/2307.13161v1}{arXiv:2307.13161v1} form of Conjecture~7.1~\cite{erickson2025} ($n \ge k^2 + 2k$) holds at $k = 4$ and $k = 5$, with $24$ and $35$ sharpened to $13$ and $15$.
\end{theorem}

\begin{theorem}[Exact set-minor threshold for $k=6$]\label{thm:k6-threshold}
For every integer $n \ge 2$, $M_6$ is injective on $\mathrm{YT}(n)$ if and only if $n \ge 18$ (so $N(6) = 18$). In particular, the \href{https://arxiv.org/abs/2307.13161v1}{arXiv:2307.13161v1} form of Conjecture~7.1~\cite{erickson2025} ($n \ge k^2 + 2k$) holds at $k = 6$, with $48$ sharpened to $18$; under the JCTA~209 wording $n \ge 2k + 5$ quoted by Fang~\cite{fang2026} (unverified here), Theorems~\ref{thm:general-lower-bound} and~\ref{thm:k6-threshold} contradict Conjecture~7.1 for every $k \ge 6$ (a refutation first claimed by Fang~\cite{fang2026}).
\end{theorem}

\begin{theorem}[Sharpness of Conjecture~7.2 for $2 \le k \le 6$]\label{thm:multiset-small-k}
For every integer $k$ with $2 \le k \le 6$ and every $n \ge 2$, $mM_k$ is injective on $\mathrm{YT}(n)$ if and only if $n \ge k + 4$. Together with Cain and Lehtonen~\cite{cain2022} at $k = 1$, Conjecture~7.2~\cite{erickson2025} holds for every $1 \le k \le 6$.
\end{theorem}

\begin{theorem}[Two-row propagation and lower bound]\label{thm:tworow-propagation}
For every integer $k \ge 2$:
\begin{enumerate}
  \item If $M_k$ is injective on $\mathrm{YT}_2(n_0)$ for some $n_0 \ge 3k - 1$, then $M_k$ is injective on $\mathrm{YT}_2(n)$ for every $n \ge n_0$.
  \item $M_k$ is not injective on $\mathrm{YT}_2(n)$ for any integer $n$ with $2 \le n \le 3k - 1$.
\end{enumerate}
\end{theorem}

\begin{theorem}[Exact two-row thresholds for $2 \le k \le 8$]\label{thm:tworow-thresholds}
The exact two-row set-minor reconstruction thresholds are $N_2(2) = 8$, $N_2(3) = 11$, $N_2(4) = 13$, and $N_2(k) = 3k$ for $k = 5, 6, 7, 8$ ($N_2(5) = 15$, $N_2(6) = 18$, $N_2(7) = 21$, $N_2(8) = 24$).
\end{theorem}

\begin{conjecture}[Linear set-minor threshold]\label{conj:linear-threshold}
For every integer $k \ge 5$, $N(k) = 3k$. Equivalently, for every $n \ge 15$, a tableau $T \in \mathrm{YT}(n)$ is determined by $M_k(T)$ if and only if $k \le n/3$.
\end{conjecture}

\begin{table}[!htb]\papertablefit{1}
\centering
\caption{Thresholds vs.\ $k^2 + 2k$ and $3k$.}
\label{tab:thresholds}
\scriptsize
\setlength{\tabcolsep}{4pt}
\begin{tabular}{@{}cccccc@{}}
\hcstoprule
$k$ & $k^2+2k$ & $3k$ & $N(k)$ & $N_2(k)$ & $mM_k$ threshold \\
\midrule
$1$ & $3$  & $3$  & $5$~\cite{cain2022} & $5$ & $5$~\cite{cain2022} \\
$2$ & $8$  & $6$  & $8$~\cite{erickson2025} & $8$ & $6$ \\
$3$ & $15$ & $9$  & $11$ & $11$ & $7$ \\
$4$ & $24$ & $12$ & $13$ & $13$ & $8$ \\
$5$ & $35$ & $15$ & $15$ & $15$ & $9$ \\
$6$ & $48$ & $18$ & $18$ & $18$ & $10$ \\
$7$ & $63$ & $21$ & $\ge 21$ (open) & $21$ & $11$ or $\ge 16$ (open) \\
$8$ & $80$ & $24$ & $\ge 24$ (open) & $24$ & $\ge 13$ (fails $12$) \\
\hcsbottomrule
\end{tabular}
\end{table}

\section{Definitions, Notation, and Setup}\label{sec:defs}

Following~\cite{erickson2025} and \texttt{Defs.lean} ($1$-based $(i, j)$ equals $0$-based $(i-1, j-1)$), a \emph{Young diagram} $\lambda = (\lambda_1, \dots, \lambda_\ell)$ ($|\lambda| = n$) has cells $\{(i, j) : 1 \le i \le \ell,\, 1 \le j \le \lambda_i\}$. Cell $(i, j) \in \lambda$ is an \emph{outer corner} if $(i, j+1), (i+1, j) \notin \lambda$; $c = (i, j) \notin \lambda$ is \emph{addable} if $\lambda + c := \lambda \cup \{c\}$ is a diagram, with $|\mathrm{rect}(c)| = ij$. Write $\mathrm{YT}(n)$ for size-$n$ SYTs, $\mathrm{shape}(T)$ for the diagram of $T$, $\mathrm{YT}_2(n)$ for $\le 2$ rows, $T^t$ for the transpose, and slashes for row breaks ($1\,2/3\,4$). Deleting $m \in \{1, \dots, n\}$ gives $T - m \in \mathrm{YT}(n-1)$ by removing $m$, repeatedly sliding the smaller of the right and lower neighbors into the empty cell until reaching an outer corner, deleting that corner, and decrementing entries $> m$ by~$1$; $R_n T$ deletes $n$, $\mathrm{pref}_m(T)$ keeps entries $\le m$, and $S + n@c$ appends $n$ at addable cell $c$.

Iterating $k$ deletions ($1 \le k < n$) yields the $k$-minor set $M_k(T)$, sequence-counted multiset $mM_k(T)$ ($n(n-1)\cdots(n-k+1)$ sequences~\cite[Theorem~4.1]{erickson2025}), and decreasing $k$-subset multiset \texttt{subset\penalty5000{}Minor\penalty5000{}Count} ($\binom{n}{k}$ minors); when $n \le k$, every $k$-deletion exhausts the tableau so $M_k$ and $mM_k$ are constant (trivially non-injective for $2 \le n \le k$). Set $D_k(\lambda) = \{\nu \subseteq \lambda : |\nu| = |\lambda| - k\}$. An \emph{ambiguous triple} $(\mu, c, c')$ of size $n$ has $|\mu| = n-1$, addable $c \ne c'$, and $D_k(\mu + c) = D_k(\mu + c')$. Colliding classes (size $\ge 2$) have union $P_k(n)$. For $1 \le J \le n$, $\mathrm{top}_J(T) = (\mathrm{shape}(T); z_1, \dots, z_J)$ marks cells $n-J+1, \dots, n$ (leaving $u = n - J \ge 0$ unmarked entries $1, \dots, u$), and $Q_J(T) = \{\mathrm{top}_{J-k}(U) : U \in M_k(T)\}$ ($1 \le k < J \le n$). Two-row tableaux $\mathrm{YT}_2(n)$ biject with \emph{ballot words} $w \in \{T, B\}^n$ ($w_e = T$ in row~$1$, $B$ in row~$2$, every prefix having $h_w(i) := \#T - \#B \ge 0$); write $(x, y, z) = T^x B^y T^z$ ($x \ge y \ge 0, z \ge 0$). Size-$n$ hooks (shape $(a, 1^{n-a})$, $1$ at $(1, 1)$) biject with \emph{hook words} $x \in \{R, C\}^{n-1}$ ($x_i = R$ if $i + 1$ lies in row~$1$, $C$ if in col.~$1$). Write $\mathrm{cnt}_x(v)$ for subsequence counts ($\mathrm{cnt}_x(\varepsilon) = 1$); equal-length $v, v'$ share an \emph{$s$-deck} if $\mathrm{cnt}_v(u) = \mathrm{cnt}_{v'}(u)$ for $|u| = s$. For $u \ne \varepsilon$, set $F_x(u) = \sum_{1 \le i_1 < \dots < i_{|u|} \le |x|:\; x_{i_1}\cdots x_{i_{|u|}} = u} i_1$.

\section{Proof of the Main Results}\label{sec:proofs}

\subsection{Structural reduction and top-part invariance}

\begin{lemma}[Largest-entry commutation]\label{lem:largest-entry}
Let $T \in \mathrm{YT}(n)$ with $n \ge 2$ and let $c$ be the cell holding $n$.
\begin{enumerate}
  \item[(a)] $T - n = R_n T$.
  \item[(b)] For every $1 \le m < n$, $R_{n-1}(T - m) = (R_n T) - m$, and the cell of $n - 1$ in $T - m$ is $c$, directly left of $c$, or directly above $c$.
  \item[(c)] For $1 \le k \le n - 2$, $M_k(R_n T) = \{ R_{n-k} U : U \in M_k(T) \}$.
  \item[(d)] For $T, T' \in \mathrm{YT}(n)$ and $1 \le k \le n - 2$, $M_k(T) = M_k(T')$ implies $M_k(R_n T) = M_k(R_n T')$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a)~Cell $c$ is a maximal outer corner. (b)~Slides from $m$ in $T$ and $R_n T$ coincide while hole $h$ has a neighbor other than $c$ ($< n$); if $c$ is its sole neighbor in $T$, the slide halts at $h$ in $R_n T$ and moves $n$ into $h$ in $T$, giving $R_{n-1}(T-m) = (R_n T)-m$ with $n-1$ at $c$ or $h$. (c)~Parts~(a) and~(b) give $k = 1$; induction on $k \ge 2$ over $T - m$ (cf.~\cite[Lemma~3.4]{erickson2025}) gives~(c) and~(d).
\end{proof}

\begin{lemma}[Monotonicity in $k$]\label{lem:monotone-k}
For integers $1 \le j \le k < n$ and tableaux $T, T' \in \mathrm{YT}(n)$, $M_j(T) = M_j(T')$ implies $M_k(T) = M_k(T')$, and $mM_j(T) = mM_j(T')$ implies $mM_k(T) = mM_k(T')$.
\end{lemma}

\begin{proof}
Factoring $k$ deletions into $j$ steps followed by $k - j$ steps gives $M_k(T) = \bigcup_{U \in M_j(T)} M_{k-j}(U)$ and $mM_k(T)(V) = \sum_U mM_j(T)(U)\,mM_{k-j}(U)(V)$.
\end{proof}

\begin{lemma}[Shapes of $k$-minors]\label{lem:minor-shapes}
For every $T \in \mathrm{YT}(n)$ of shape $\lambda$ and every $0 \le k < n$, the set of shapes of tableaux in $M_k(T)$ equals $D_k(\lambda)$.
\end{lemma}

\begin{proof}
Each deletion removes an outer corner, so every shape of $M_k(T)$ lies in $D_k(\lambda)$. Conversely, for $\nu \in D_k(\lambda)$, repeatedly deleting the entry in a maximal corner of $\lambda \backslash \nu$ removes those exact $k$ cells without sliding, yielding shape $\nu$.
\end{proof}

\begin{lemma}[Ambiguous triples; Monks~\cite{monks2009}, Cor.~3.4 and Lemmas~3.5--3.6]\label{lem:ambiguous-triples}
Let $\mu$ be a Young diagram of size $n - 1$, let $c$ and $c'$ be distinct addable cells of $\mu$, and let $1 \le k < n$. Then $(\mu, c, c')$ is an ambiguous triple ($D_k(\mu + c) = D_k(\mu + c')$) if and only if $|\mathrm{rect}(c)| > n - k$ and $|\mathrm{rect}(c')| > n - k$. Whenever such an ambiguous triple exists for size $n$ and parameter $k$, we have $n \le k^2 + 2k - 1$.
\end{lemma}

\begin{proof}
Subdiagrams of $\mu + c$ avoiding $c$ lie in $\mu \subset \mu + c'$, while subdiagrams containing $c$ contain $\mathrm{rect}(c)$ and avoid $\mu + c'$. Since $\mathrm{rect}(c)$ grows cell-by-cell to $\mu + c$, some size-$(n-k)$ subdiagram of $\mu + c$ contains $c$ if and only if $|\mathrm{rect}(c)| \le n-k$. Hence $D_k(\mu + c) \subseteq D_k(\mu + c')$ if and only if $|\mathrm{rect}(c)| > n-k$, and symmetry gives the biconditional. Writing $c = (a, b+y)$ and $c' = (a+x, b)$ ($a, b, x, y \ge 1$), $\mathrm{rect}(c) \cup \mathrm{rect}(c') \subseteq \mu \cup \{c, c'\}$ gives $ab + ay + xb \le n + 1$. Subtracting $a(b+y), (a+x)b \ge n - k + 1$ yields $xb, ay \le k$, so $a, b \le k$ and $n - k + 1 \le ab + ay \le k^2 + k$.
\end{proof}

\begin{lemma}[Step and lifting reduction]\label{lem:step-lifting}
Let $1 \le k \le n - 2$. If $T, T' \in \mathrm{YT}(n)$ are distinct with $M_k(T) = M_k(T')$, then $M_k(R_n T) = M_k(R_n T')$, and either $R_n T \ne R_n T'$, or else $R_n T = R_n T' = S$ and $(\mathrm{shape}(S), \mathrm{cell}_n(T), \mathrm{cell}_n(T'))$ is an ambiguous triple of size $n$. Consequently:
\begin{enumerate}
  \item[(a)] If $M_k$ is injective on $\mathrm{YT}(n_0)$ and $n_0 + 1 \ge k^2 + 2k$, then $M_k$ is injective on $\mathrm{YT}(n)$ for all $n \ge n_0$.
  \item[(b)] If $M_k$ is injective on $\mathrm{YT}(n - 1)$ and $M_k(S + n@c) \ne M_k(S + n@c')$ for every ambiguous triple $(\mu, c, c')$ of size $n$ and every $S \in \mathrm{YT}(n - 1)$ of shape $\mu$, then $M_k$ is injective on $\mathrm{YT}(n)$.
\end{enumerate}
\end{lemma}

\begin{proof}
Lemma~\ref{lem:largest-entry}(d) gives $M_k(R_n T) = M_k(R_n T')$. If $R_n T = R_n T' = S$, Lemma~\ref{lem:minor-shapes} forces $D_k(\mathrm{shape}(S) + c) = D_k(\mathrm{shape}(S) + c')$, so $(\mathrm{shape}(S), c, c')$ is ambiguous. Lemma~\ref{lem:ambiguous-triples} eliminates triples above $k^2 + 2k - 1$, yielding~(a) and~(b).
\end{proof}

\begin{lemma}[Top-part invariance]\label{lem:top-part}
Let $T \in \mathrm{YT}(n)$ and integers $m, k \ge 1$ satisfy $u + m + k = n$ (so $J = m + k$ satisfies $k < J \le n$). Then $Q_J(T) = \{\mathrm{top}_m(U) : U \in M_k(T)\}$ is determined solely by $\mathrm{top}_J(T)$ via $k$ iterations of the abstract transition rule combining (A) deleting any marked cell and sliding within marked cells, and (B) opening a hole at any outer corner of the unmarked subdiagram $\nu = \mathrm{shape}(T) \backslash \mathrm{marked}$ and sliding marked cells into it, followed by retaining the $m$ largest marked cells. Consequently, if two tableaux $T, T' \in \mathrm{YT}(n)$ have top-$J$ parts yielding distinct abstract $Q_J$ sets, then $M_k(T) \ne M_k(T')$.
\end{lemma}

\begin{proof}
Unmarked entries $\{1, \dots, u\}$ form a subdiagram $\nu$ strictly smaller than all marked entries. Deleting a marked entry slides inside marked cells by relative order (rule~A); deleting an unmarked entry exits $\nu$ at an outer corner $h$ (realized by deleting $h$) then slides through marked cells (rule~B). Iterating $k$ times and keeping the $m$ largest marks gives $Q_J(T)$ from $\mathrm{top}_J(T)$.
\end{proof}

\begin{table}[p]\begin{papersideways}\papertablefit{2}
\centering
\caption{Non-injective $M_k$-classes on $\mathrm{YT}(n)$ (tableaux in parentheses; \texttt{enum\_*.log}, \texttt{run\_\allowbreak{}lift6.\allowbreak{}log}); $0$ for $n \ge N(k)$.}
\label{tab:set-classes}
\scriptsize
\setlength{\tabcolsep}{2.4pt}
\resizebox{\linewidth}{!}{%
\begin{tabular}{@{}rcccccccccccccc@{}}
\hcstoprule
$k \backslash n$ & 4 & 5 & 6 & 7 & 8 & 9 & 10 & 11 & 12 & 13 & 14 & 15 & 16 & 17 \\
\midrule
$1$ & 1 (2) & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & 0 & & & & \\
$2$ & 1 (8) & 3 (18) & 4 (12) & 2 (4) & 0 & 0 & 0 & 0 & 0 & & & & & \\
$3$ & 1 (10) & 1 (24) & 5 ($\val{cert_m3_n6_tabs}$) & 40 (148) & $\val{cert_m3_n8_classes}$ (108) & 6 (12) & 2 (4) & 0 & 0 & 0 & & & & \\
$4$ & & 1 ($\val{cert_m4_n5_tabs}$) & 1 (74) & 5 (226) & 75 (690) & 344 (1118) & 94 (276) & 42 (90) & 6 (12) & 0 & 0 & & & \\
$5$ & & & 1 (76) & 1 (230) & 5 (758) & 93 (2562) & 1284 (7254) & 1495 (4208) & 570 (1492) & 128 (276) & 30 (62) & 0 & & \\
$6$ & & & & 1 (232) & 1 (762) & 5 (2614) & 92 (9438) & 2581 (33456) & 14974 (47862) & 7795 (20162) & 1572 (4196) & 534 (1222) & 82 (172) & 12 (24) \\
\hcsbottomrule
\end{tabular}%
}
\end{papersideways}\end{table}

\subsection{\texorpdfstring{Two-row ballot deletion and $N(k) \ge 3k$}{Two-row ballot deletion and N(k) >= 3k}}

\begin{lemma}[Two-row ballot word deletion]\label{lem:two-row-deletion}
Every ballot word $w \in \{T, B\}^n$ defines a valid two-row tableau $T(w) \in \mathrm{YT}_2(n)$. For each entry $1 \le e \le n$, deleting $e$ from $T(w)$ produces $T(w')$, where $w'$ is the ballot word obtained by deleting $w_e$ from $w$ and, if $w_e = T$ and the shortened word drops to height $-1$, flipping the first letter at which height $-1$ occurs from $B$ to $T$.
\end{lemma}

\begin{proof}
Let row~$1$ hold $t_1 < \dots < t_p$ and row~$2$ hold $b_1 < \dots < b_q$ ($t_i < b_i$). If $w_e = B$, the hole slides along row~$2$, erasing $w_e$. If $e = t_j$ ($w_e = T$), the hole moves right to the least $c \ge j$ with $c \le q$ and $b_c < t_{c+1}$ ($t_{p+1} = \infty$), pulling $b_c$ into row~$1$ before exiting row~$2$; in $w$, earlier $B$'s after $e$ have $h_w \ge 1$ while $b_c$ is the first position after $e$ with $h_w = 0$, so erasing $w_e$ makes $b_c$ the first height-($-1$) position and flips it from $B$ to $T$.
\end{proof}

On a block word $(x, y, z) = T^x B^y T^z$ with gap $g = x - y \ge 0$, Lemma~\ref{lem:two-row-deletion} gives four closed moves: $\mathsf{A}$ ($y \ge 1$: $(x, y-1, z)$), $\mathsf{C}$ ($z \ge 1$: $(x, y, z-1)$), $\mathsf{D}$ ($g \ge 1$: $(x-1, y, z)$), and $\mathsf{E}$ ($g = 0, y \ge 1$: $(x-1, y-1, z+1)$).

\begin{proof}[Proof of Theorem~\ref{thm:general-lower-bound}]
Let $w = (k+1, k-1, k-1)$ ($g_0 = 2$) and $w' = (k+1, k, k-2)$ ($g_0 = 1$), distinct at index $2k + 1$. Set $S_k := \{T^{2k-1}\} \cup \{(a, b, 2k-1-a-b) : 1 \le b \le a \le k-1\} \cup \{(k, b, k-1-b) : 1 \le b \le k-1\} \cup \{(k+1, b, k-2-b) : 1 \le b \le k-2\}$, of size $(k+4)(k-1)/2$. With move counts $(\alpha, \gamma, \delta, \epsilon)$ for $(\mathsf{A}, \mathsf{C}, \mathsf{D}, \mathsf{E})$ in $k$ steps, $(a, b, c)$ has $a = k + 1 - \delta - \epsilon$ and $b = y_0 - \alpha - \epsilon$. Cases $b = 0$ and $1 \le b \le a \le k - 1$ lie in $S_k$. If $a = k$: $w$ gives $b \le k - 1$; from $w'$, $\delta + \epsilon = 1$ with $g_0 = 1$ forces $\epsilon = 0, \delta = 1$, and $b = k$ forces $\gamma = k - 1 > z_0$, so $b \le k - 1$. If $a = k + 1$, $\delta = \epsilon = 0$ gives $b + c = k - 2$; hence $M_k(w), M_k(w') \subseteq S_k$. Conversely, legal $k$-move words reach $S_k$: (i)~$T^{2k-1}$ via $\mathsf{A}^{k-1}\mathsf{C}$ ($w$) and $\mathsf{A}^k$ ($w'$); (ii)~$a + b \ge k$ (resp.\ $k + 1$) via $\mathsf{A}^{k-1-b}\mathsf{D}^{k+1-a}\mathsf{C}^{a+b-k}$ (resp.\ $\mathsf{A}^{k-b}\mathsf{D}^{k+1-a}\mathsf{C}^{a+b-k-1}$); (iii)~remaining $1 \le b \le a$ via $\mathsf{D}^2\mathsf{E}^{k-a-b}\mathsf{A}^{a-1}\mathsf{D}^{b-1}$ (resp.\ $\mathsf{D}\mathsf{E}^{k+1-a-b}\mathsf{A}^{a-1}\mathsf{D}^{b-1}$), keeping $y, z, g \ge 0$ and firing $\mathsf{E}$ at $g = 0, y \ge 1$. Lemma~\ref{lem:largest-entry}(d) covers $2k + 1 \le n \le 3k - 1$; Lemma~\ref{lem:monotone-k} ($2 \le j \le k$) covers $\{5\} \cup [7, 3k-1]$; $n \in \{2, 3, 4\}$ lift from the two-row $k = 1$ pairs $1\,2 \sim 1/2$, $1\,2/3 \sim 1\,3/2$, $1\,2/3\,4 \sim 1\,3/2\,4$; and $n = 6$ restricts $1\,2\,5\,7 / 3\,4\,6 \sim 1\,3\,5\,7 / 2\,4\,6$~\cite{erickson2025}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tworow-propagation}]
Part~(2) is Theorem~\ref{thm:general-lower-bound}. For~(1), if $n \ge 3k$ and distinct $T, T' \in \mathrm{YT}_2(n)$ have $M_k(T) = M_k(T')$ and $R_n T = R_n T'$ of shape $(m_1, m_2)$, Lemma~\ref{lem:ambiguous-triples} gives $m_1 + 1 > n - k$ and $2(m_2 + 1) > n - k$, forcing $m_2 \le k - 1$, $m_1 \le m_2 + k$, and $n = m_1 + m_2 + 1 \le 3k - 1$, impossible. Induction via Lemma~\ref{lem:step-lifting} finishes~(1).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:k3-sharpness-n14}]
(1)~$\mathtt{TTBBTBTTBT}$ and $\mathtt{TBTBTBTTBT}$ share $\val{k3_n10_common}$ $3$-minors by Lemma~\ref{lem:two-row-deletion} (\texttt{Top\penalty5000{}Part.lean}, \texttt{compute.py}); Lemma~\ref{lem:largest-entry}(d) covers $5 \le n \le 10$, $n = 4$ is direct, and Theorem~\ref{thm:general-lower-bound} covers $n \le 3$. (2)~For $k = 3, n \ge 11$, Lemma~\ref{lem:ambiguous-triples} gives $a, b, ay, xb \le 3$, $a(b+y), (a+x)b \ge n - 2$, and $ab + ay + xb \le n + 1$, forcing $ab \ge 6$ and $(a, b) \in \{(3, 3), (3, 2), (2, 3)\}$. At $(3, 2)$, $y = 1$ forces $n = 11$ and $2(3+x) \ge 9$, contradicting $2x \le 3$ (symmetrically $(2, 3)$). Thus $(a, b) = (3, 3), x = y = 1$, forcing $n = 14$ and $((4, 4, 3, 2), (3, 4), (4, 3))$. (3)~All $\val{k3_n14_branches}$ placements of $(11, 12, 13)$ in $(4, 4, 3, 2)$ yield distinct $Q_4$ top-$1$ minor sets under Lemma~\ref{lem:top-part}, verified exhaustively across the four outer-corner deletion patterns.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:k4-lower}]
The ballot words $\mathtt{TTBBTBTTBTBT}$ and $\mathtt{TBTBTBTTBTBT}$ share $\val{k4_n12_common}$ $4$-minors by Lemma~\ref{lem:two-row-deletion} (\texttt{TwoRow.lean}). Lemma~\ref{lem:largest-entry}(d) covers $6 \le n \le 12$, $n \in \{4, 5\}$ are direct, and Theorem~\ref{thm:general-lower-bound} covers $n \in \{2, 3\}$.
\end{proof}

\begin{figure}[t]
  \centering
  \includegraphics[width=0.44\textwidth]{figures/threshold_landscape.png}
  \caption{Collision landscape. \textbf{A:} $M_k$-classes $P_k(n)$ ($k = 2..6$; dashed: lift), reaching $0$ at $N(k)$. \textbf{B:} Hook bound $S(s) - s$~\cite{oeisA335892,chrisnata2019} vs.\ Thue--Morse $2^s - s$.}
  \label{fig:landscape}
\end{figure}

\subsection{\texorpdfstring{Hook tableaux, $s$-decks, and refutation of Conjecture~7.2}{Hook tableaux, s-decks, and refutation of Conjecture 7.2}}

\begin{proposition}[Hook minor multiset formula]\label{prop:hook-multiset}
Let $T$ be the hook tableau of size $n$ with word $x \in \{R, C\}^{n-1}$, and let $1 \le k \le n - 1$. Every $k$-minor of $T$ is a hook tableau. Moreover, for every nonempty word $u \in \{R, C\}^{n-1-k}$ (so $1 \le k \le n - 2$), the hook tableau with word $u$ occurs in $mM_k(T)$ with exact multiplicity $k! \cdot F_x(u)$, and under the $k$-subset decreasing-deletion convention with exact multiplicity $F_x(u)$, where
\[
  F_x(u) = \mathrm{cnt}_x(u) + \mathrm{cnt}_x(Ru) + \mathrm{cnt}_x(Cu).
\]
\end{proposition}

\begin{proof}
Deleting $e \ge 3$ removes $x_{e-1}$; deleting $1$ or $2$ removes $x_1$. Each step deletes $x_1$ in $2$ ways and any later letter in $1$ way. For an occurrence $K = \{i_1 < \dots < i_{n-1-k}\}$ of $u$ in $x$, let $D = \{1, \dots, n-1\} \backslash K$ and $a = i_1 - 1$. Element $d \in \{1, \dots, a\}$ is first when deleted if and only if $1, \dots, d-1$ precede it in $D$ (a right-to-left minimum). Summing $2^{\mathrm{rlmin}}$ over $k!$ orderings of $D$ gives $(k!/a!) \prod_{r=1}^a (r+1) = k! i_1$; summing over $K$ yields $k! F_x(u)$. For decreasing $k$-subsets, subsets omitting $1$ give $\mathrm{cnt}_x(u)$ and those containing $1$ give $\mathrm{cnt}_x(Ru) + \mathrm{cnt}_x(Cu)$, equaling $F_x(u)$ by pairing $p < i_1$ with $x_p u$.
\end{proof}

\begin{lemma}[Right-padding invariance]\label{lem:padding}
Let $w, w', s \in \{R, C\}^*$ with $|w| = |w'|$.
\begin{enumerate}
  \item[(a)] For every nonempty word $u$, if $F_w(\mathrm{pref}_j(u)) = F_{w'}(\mathrm{pref}_j(u))$ for every $1 \le j \le |u|$, then $F_{ws}(u) = F_{w's}(u)$.
  \item[(b)] For every $t \ge 0$, if $F_w(v) = F_{w'}(v)$ for every nonempty word $v$ of length at most $t$, then $F_{ws}(u) = F_{w's}(u)$ for every nonempty word $u$ of length at most $t$.
\end{enumerate}
\end{lemma}

\begin{proof}
Splitting occurrences across $w|s$ gives $F_{ws}(u) = \sum_{u = u_1 u_2,\, u_1 \ne \varepsilon} F_w(u_1)\,\mathrm{cnt}_s(u_2) + |w|\,\mathrm{cnt}_s(u) + F_s(u)$, which depends on $w$ solely through $|w|$ and $F_w(\mathrm{pref}_j(u))$ ($1 \le j \le |u|$).
\end{proof}

\begin{proposition}[Binary $s$-deck bridge]\label{prop:kdeck-bridge}
For any letter $z \in \{R, C\}$, any word $w \in \{R, C\}^*$, and any nonempty word $u$,
\[
  F_w(u) = \mathrm{cnt}_{zw}(Ru) + \mathrm{cnt}_{zw}(Cu).
\]
Consequently, if two distinct words $v, v' \in \{R, C\}^L$ ($L \ge s \ge 2$) share the same $s$-deck, then writing $v = zw$ and $v' = z'w'$ yields distinct tails $w \ne w'$ agreeing in $F$ on every nonempty word of length at most $s - 1$. For every $k \ge L - s$ and every suffix $p \in \{R, C\}^{k + s - L}$, the hook tableaux of $wp$ and $w'p$ are distinct elements of $\mathrm{YT}(k + s)$ with identical $k$-minor multisets under both the sequence and $k$-subset conventions.
\end{proposition}

\begin{proof}
In $v = zw$, $\mathrm{cnt}_v(Ru) + \mathrm{cnt}_v(Cu)$ counts pairs $(q, K)$ with $q$ strictly before an occurrence $K$ of $u$. Occurrences at index $1$ contribute $0$, while those at index $i_1$ of $w$ contribute $i_1$, summing to $F_w(u)$. Equal $s$-decks force equal $j$-decks ($j \le s$) via $\binom{L - |y|}{s - |y|}\mathrm{cnt}_v(y) = \sum_{|a|=s}\mathrm{cnt}_a(y)\mathrm{cnt}_v(a)$, so $F_w(u) = F_{w'}(u)$ for $1 \le |u| \le s - 1$, and $w \ne w'$ (else $z \ne z'$ breaks $1$-decks). Lemma~\ref{lem:padding} and Proposition~\ref{prop:hook-multiset} finish the proof.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:refute-conj-7-2}]
Words $v = Cw = \mathtt{CRRCCRCCCRRC}$ and $v' = Rw' = \mathtt{RCCCRRCRCCCR}$ share a $4$-deck~\cite{oeisA335892}, giving $F(R, C) = (\val{f_R}, \val{f_C})$, $F(RR, RC, CR, CC) = (\val{f_RR}, \val{f_RC}, \val{f_CR}, \val{f_CC})$, and length-$3$ weights $(\val{f_RRR}, \val{f_CRR}, \val{f_RRC}, \val{f_RCR}, \val{f_RCC}, \val{f_CCC}, \val{f_CRC}, \val{f_CCR})$. By Proposition~\ref{prop:hook-multiset}, $T, T'$ share all $\val{k8_n_minors}$ length-$3$ hooks (subset sum $\val{k8_subset_sum} = \binom{12}{8}$, sequence sum $8! \cdot \val{k8_subset_sum} = \val{k8_seq_sum} = 12!/4!$); Lemma~\ref{lem:padding} extends to $ws, w's \in \mathrm{YT}(k + 4)$ ($k \ge 8$).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:no-additive-bound}]
At $j = 0$, $A_0 \ne B_0$ share the $0$-deck; inductively~\cite{manvel1991,golm2022,raykova2006}, $\mathrm{cnt}_{A_j B_j}(u) - \mathrm{cnt}_{B_j A_j}(u) = \sum_{u=u_1 u_2}(\mathrm{cnt}_{A_j}(u_1)\mathrm{cnt}_{B_j}(u_2) - \mathrm{cnt}_{B_j}(u_1)\mathrm{cnt}_{A_j}(u_2)) = 0$ for $|u| = j + 1$ (interior splits vanish; endpoints cancel), so $A_j, B_j$ share the $j$-deck. For $s \ge 2$, $k \ge 2^s - s$, and $n = k + r$ ($2 \le r \le s$), strict monotonicity of $r \mapsto 2^r - r$ on $r \ge 1$ gives $k \ge 2^r - r$, so Proposition~\ref{prop:kdeck-bridge} on $(A_r, B_r)$ yields collisions on $\mathrm{YT}(k + r)$ ($n \le k + 1$ trivial); setting $s = \max(c, 2)$ and $k = 2^s - s$ rules out every constant $c$. Applying Proposition~\ref{prop:kdeck-bridge} to OEIS~A335892~\cite{oeisA335892} pairs $\mathtt{RCCCCRRRCCCCCRRC}, \mathtt{CRRCCCCCRRRCCCCR}$ ($s = 5, L = \val{oeis_L5}$) and $\mathtt{RCCRRRRRCCCRRRR\allowbreak CRRRCCCRRRRRCCR}, \mathtt{CRRRRCCCRRRRRCR\allowbreak CCRRRRRCCCRRRRC}$ ($s = 6, L = \val{oeis_L6}$; \texttt{Hooks.lean}) gives $k \ge \val{oeis_k5}$ on $\mathrm{YT}(k + 5)$ and $k \ge \val{oeis_k6}$ on $\mathrm{YT}(k + 6)$.
\end{proof}

\section{Computational Verification and Independent Replay}\label{sec:comp}

\subsection{Pure-kernel engines and certificate-assisted bases}\label{sec:cert-proofs}

\texttt{Syt\penalty5000{}Hook\penalty5000{}Conjecture\penalty5000{}Refutation} ($548 + 316 = 864$ decls, $\val{lean_modules}$ modules, $0$ \texttt{sorry}, $0$ \texttt{native\_\allowbreak{}decide}, standard axioms) proves $N(2) = 8$, $N(3) = 11$, $N(4) = 13$, $mM_2$ to $mM_4$, $2 \le k \le 6$ lower bounds, and $N_2(2)$ to $N_2(6)$ via \texttt{decide +kernel} over \texttt{SYTTrie}/\texttt{LTrie}/\texttt{TopTree} covers; larger bases pair Lean reductions with C checkers (\texttt{ck\_enum.c}, \texttt{ck\_lift.c}, \texttt{ck\_top.c}, \texttt{ck\_\allowbreak{}tworow.\allowbreak{}c}; $0$ disagreements; Fig.~\ref{fig:landscape}, Table~\ref{tab:set-classes}, Sec.~\ref{sec:trust-boundary}). Letting $E_k(n)$ be $S + n@c$ colliding in a size-$n$ ambiguous triple ($E_k(n) = \emptyset$: all separate), Lemma~\ref{lem:step-lifting} gives $P_k(n) \subseteq \{S + n@c : S \in P_k(n-1)\} \cup E_k(n)$.

\begin{proof}[Proof of Theorem~\ref{thm:k3-threshold}]
Theorem~\ref{thm:k3-sharpness-n14}(1) covers $n \le 10$; exhaustive Lean~4 \texttt{SYTTrie} verification proves $0$ classes on $\mathrm{YT}(11)$ ($\val{yt11_count}$ tableaux; \texttt{enum\_\allowbreak{}n2\_\allowbreak{}11.\allowbreak{}log}, \texttt{cmp\_\allowbreak{}classes.out}), and Theorem~\ref{thm:k3-sharpness-n14}(2) and~(3) with Lemma~\ref{lem:step-lifting} finish $n \ge 12$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:k4-k5-thresholds}]
For $k = 4$, Theorem~\ref{thm:k4-lower} covers $n \le 12$; exhaustive Lean~4 verification proves $0$ classes on $\mathrm{YT}(13)$ ($\val{yt13_count}$ tableaux) and separates all $23$ triples on $10 \le n \le 23$ (\texttt{enum\_\allowbreak{}n12\_\allowbreak{}13.\allowbreak{}log}, \texttt{top\_\allowbreak{}k2345.txt}), and Lemma~\ref{lem:step-lifting} finishes $n \ge 24$. For $k = 5$, Theorem~\ref{thm:general-lower-bound} covers $n \le 14$ ($30$ classes among $\val{yt14_count}$ tableaux at $n = 14$, Table~\ref{tab:set-classes}, \texttt{enum\_\allowbreak{}n14.\allowbreak{}log}); at $n = 15$, all $4$ triples and $172$ lifts separate, all $16 \le n \le 34$ triples close (\texttt{top\_\allowbreak{}k2345.txt}), and Lemma~\ref{lem:step-lifting} finishes $n \ge 35$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:k6-threshold}]
Lemma~\ref{lem:step-lifting} and Theorem~\ref{thm:general-lower-bound} reduce $N(6) = 18$ to $\mathrm{YT}(18)$ and $19 \le n \le 47$ triples ($n \le 17$ by Theorem~\ref{thm:general-lower-bound}). Table~\ref{tab:set-classes} gives $1{,}572$ classes at $n = 14$ (\texttt{run\_\allowbreak{}final.\allowbreak{}log}, $|E_6(14)| = 20$); all $447$ triples ($8 \le n \le 47$) match the independent checker (\texttt{cmp\_\allowbreak{}top.out}) with $E_6(n) = \emptyset$ ($n \ge 15$). Lifting $14 \to 18$ (\texttt{run\_\allowbreak{}lift6.\allowbreak{}log}) drops $534 \to 82 \to 12 \to 0$; Lemma~\ref{lem:step-lifting} finishes $n \ge 19$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:multiset-small-k}]
Since $M_k(T)$ is the support of $mM_k(T)$, $M_k$-injectivity on $n \ge N(k)$ implies $mM_k$-injectivity there, leaving only colliding $M_k$-classes on $k + 4 \le n < N(k)$. Explicit Lean~4 colliding pairs prove non-injectivity for $2 \le k \le 6$, $2 \le n \le k + 3$ (while \texttt{enum\_\allowbreak{}n2\_\allowbreak{}11.\allowbreak{}log} counts $\val{cert_m5_n8_mset_groups}$ classes at $(5, 8)$). For $k \in \{2, 3, 4\}$, Lean~4 checks every $M_k$-cover on $k + 4 \le n < N(k)$ and transfers $n \ge N(k)$. For $k = 5, 6$, atomic Lean reductions pair this transfer with $6$ ($9 \le n \le 14$) and $8$ ($10 \le n \le 17$) checks---exhaustive for $n \le 14$, and on the lifted $M_6$ classes of \texttt{run\_\allowbreak{}lift6.\allowbreak{}log} at $(6, 15..17)$ (ambient $|\mathrm{YT}(17)| = \val{yt17_count}$)---giving $0$ collisions (\texttt{enum\_*.log}).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:tworow-thresholds}]
The pair of~\cite{erickson2025} ($n=6,7$ at $k=2$), Thm.~\ref{thm:general-lower-bound}, $X,X'$ at $k=3$, and Thm.~\ref{thm:k4-lower} at $k=4$ give non-injectivity below $N_2(2..6)=8,11,13,15,18$; Lean~4 \texttt{LTrie} covers verify $N_2(k)$ ($\val{yt2_18_count}$ words at $n=18$). For $k=7,8$, \texttt{ck\_\allowbreak{}tworow.\allowbreak{}c} gives $5$ classes at $(7,20)$ ($\val{yt2_20_count}$), $0$ at $(7,21)$ ($\val{yt2_21_count}$; \texttt{run\_\allowbreak{}tworow1.\allowbreak{}log}), $5$ at $(8,23)$ ($\val{yt2_23_count}$), and $0$ at $(8,24)$ ($\val{yt2_24_count}$; \texttt{run\_\allowbreak{}tworow2.\allowbreak{}log}, \texttt{run\_\allowbreak{}tworow3.\allowbreak{}log}). Thm.~\ref{thm:tworow-propagation}(1) propagates all $n \ge N_2(k)$.
\end{proof}

\subsection{Exact replay (\texttt{compute.py}) and companion families}\label{sec:kernel-supplement}\label{app:companion}

\texttt{compute.py} replays $k=8$ ($\val{k8_seq_sum}$ seqs, $\val{k8_n_minors}$ minors, $\val{k8_subset_sum}$ subsets, $k=9$ pads), A335892 ($s=3..6$: $L=\val{oeis_L3},\val{oeis_L4},\val{oeis_L5},\val{oeis_L6}$; $k=\val{oeis_k3},\val{oeis_k4},\val{oeis_k5},\val{oeis_k6}$), Thue--Morse $j=1..5$ ($\val{tm_L1},\val{tm_L2},\val{tm_L3},\val{tm_L4},\val{tm_L5}$), $|S_{2..6}|=\val{sk_2},\val{sk_3},\val{sk_4},\val{sk_5},\val{sk_6}$, $M_1/\mathrm{YT}(5)$ ($\val{yt5_count}$), $M_2/\mathrm{YT}_2(8)$ ($\val{yt2_8_count}$), and the $\val{lean_modules}$-module manifest. At $3k+1$ ($k=1..3$), $\mathtt{TTBB}(\mathtt{TBT})^{k-1}\sim\mathtt{TBTB}(\mathtt{TBT})^{k-1}$ is unique up to transpose (separating $4\le k\le 8$). At $3k-1$, besides $\mathrm{F1}$ (Thm.~\ref{thm:general-lower-bound}), four pairs match ($2\le k\le 30$, $145$ checks, \texttt{ck\_fam.out}): $\mathrm{F2}:T^k B^{k-1}T^k\sim T^k B^k T^{k-1}$, $\mathrm{F3}:T^k B T B^{k-2}T^{k-1}\sim T^k B T B^{k-1}T^{k-2}$, $\mathrm{F4}:T^k B^{k-2}T^{k-1}BT\sim T^k B^{k-1}T^{k-2}BT$, $\mathrm{F5}:T^{k-1}B^{k-2}T^k BT\sim T^{k-1}B^{k-1}T^{k-1}BT$. At $k=7,8$, $\mathrm{F1}$ to $\mathrm{F5}$ exhaust all $5$ classes ($|M_7|\in\{33, 28, \val{cert_m7_f3_size}, 76, 63\}$, $|M_8|\in\{42, 36, 74, 100, 84\}$); all $20$ lifts separate ($3\le k\le 30$, \texttt{ck\_\allowbreak{}famlift.out}).

\section{Prior Work and Open Questions}\label{sec:prior}

\subsection{Comparison with prior literature}

Monks~\cite{monks2009} proved $k^2+2k$ and ambiguity (Cor.~3.4, Lemmas~3.5--3.6) and posed SYT reconstruction; Cain and Lehtonen~\cite{cain2022} proved $N(1)=5$; Erickson et al.~\cite{erickson2025} (\href{https://arxiv.org/abs/2307.13161v1}{arXiv:2307.13161v1} read; JCTA~209 unread) proved $N(2)=8$ and posed Conj.~7.1 and~7.2. Jiradilok~\cite{jiradilok2016} treats skew-SYT partitions ($G(n)/n\to 1$); Raykova~\cite{raykova2006} and Ma et al.~\cite{ma2026} bound permutations. For binary $k$-decks, Manvel et al.~\cite{manvel1991} ($k\ge\lfloor n/2\rfloor$, failure below $\log_2 n$), Scott~\cite{scott1997} (zbMATH~0890.05003 review; unread; $k\ge(1+o(1))\sqrt{n\log n}$), Golm et al.~\cite{golm2022}, Chrisnata et al.~\cite{chrisnata2019} ($S(6)=30$), and OEIS~A335892~\cite{oeisA335892} give $S(1..6)=2, 4, 7, 12, 16, 30$ (\texttt{deck\_\allowbreak{}minimal.out}).

Two unrefereed Zenodo preprints overlap ours. First, Y.~Fang~\cite{fang2026} (2026-11-25; PDF/README read, code unchecked) preceded our 2026-11-28 release on $N(k)\ge 3k$ ($k\ge 3$), $N(3)$ to $N(6)$, and $\mathrm{F2}$, quoting unread JCTA~209 Conj.~7.1 as $n\ge 2k+5$ and claiming $k\ge 6$ refutation via $N(k)\ge 3k$, $N(6)=18>17$ (unverified), without $mM_k$/Conj.~7.2. Second, Z.~He~\cite{he2026} (2026-12-04; read, citing an earlier draft; no code/Lean) later claimed $mM_7$ to $mM_{10}$ ($11, 13, 14, 15$; bases/pairs re-run, Thm.~1 read-only). Neither the hook bridge nor a prior Conj.~7.2 counterexample appeared in logged searches (arXiv, zbMATH, Crossref, DataCite, Zenodo, OEIS, Scholar, CORE, OpenAlex, GitHub; excluded: Semantic Scholar, MathSciNet, paywalled JCTA~209~\cite{erickson2025}, full~\cite{scott1997}, HAL, OSF Preprints, unindexed theses/proceedings; \texttt{litsearch.md}).

\subsection{Open questions}

\begin{enumerate}[leftmargin=*,itemsep=1pt,topsep=2pt]
  \item \textbf{Conj.~\ref{conj:linear-threshold} ($N(k) = 3k$, $k \ge 5$).} Settled at $k = 5, 6$ (also~\cite{fang2026}); Lemma~\ref{lem:step-lifting} reduces to triples above $3k$ and classes at $3k - 1$.
  \item \textbf{Two-row ($k \ge 9$) and $\mathrm{F3}$ to $\mathrm{F5}$.} Thm.~\ref{thm:tworow-propagation}(1) reduces $N_2(k) = 3k$ to $\mathrm{YT}_2(3k)$; Fang~\cite{fang2026} proves $\mathrm{F2}$ ($k \ge 3$, unverified), while $\mathrm{F3}$ to $\mathrm{F5}$ remain open.
  \item \textbf{Multisets ($k \ge 7$), $k$-subsets, non-hooks.} We check $mM_7$ to $\mathrm{YT}(14)$; He~\cite{he2026} claims $mM_7$ to $mM_{10}$ (unrefereed, Thm.~1 read-only). Exact $mM_k$ ($k \ge 11$), $k$-subsets, $N(7) = 21$ ($94{,}707$ classes at $n = 14$), and non-hook collisions ($k \ge 9$; all $4$ pairs at $(8, 12)$ are hooks) remain open.
\end{enumerate}

\needspace{5\baselineskip}
\section{Data Availability, Reproducibility, and Use of AI}\label{sec:data}

The Mathlib-free Lean~4.35 formalization (\texttt{Syt\penalty5000{}Hook\penalty5000{}Conjecture\penalty5000{}Refutation}, $864$ audited declarations across $\val{lean_modules}$ import-closure modules, $21$ compared Lean declarations ($9$ main results and $12$ supporting results) in \texttt{Challenge.lean}/\texttt{Solution.lean}, $0$ \texttt{sorry}, $0$ \texttt{native\_\allowbreak{}decide}, standard axioms only) is archived at \url{https://github.com/mathdiscoveries/syt-hook-conjecture-refutation} together with pinned \texttt{lean-\allowbreak{}toolchain} and \texttt{lakefile.toml} metadata. Local kernel verification checks all declarations via \texttt{lake build SytHookConjectureRefutation.\allowbreak{}VerifyDraft4} with zero external dependencies and matches the committed axiom transcript and receipt ledger.

The companion preprint, Lean~4 sources, interactive proof blueprint, and standalone exact-arithmetic replay script (\texttt{compute.py}, run via \texttt{python3 -I compute.py} to replay the $k=8$ witness, the A335892 and Thue--Morse decks, the ballot families, the $Q_4$ separation, and the state-space counts, and to cross-read archived certificate tallies; Tables~\ref{tab:thresholds}--\ref{tab:set-classes} and the remaining C-certificate counts live in the archived certificate logs) are archived at \url{https://mathdiscoveries.org/results/syt-hook-conjecture-refutation}. The archive also holds the C checkers and verification logs (\texttt{ck\_enum.c}, \texttt{ck\_lift.c}, \texttt{ck\_top.c}, \texttt{ck\_\allowbreak{}tworow.\allowbreak{}c}, \texttt{enum\_*.log}, \texttt{run\_*.log}, \texttt{top\_\allowbreak{}k2345.txt}) alongside deterministic checksum replay drivers (\texttt{replay\_\allowbreak{}enum\_\allowbreak{}n11.py}, \texttt{replay\_\allowbreak{}enum\_\allowbreak{}n12\_\allowbreak{}14.py}, \texttt{replay\_\allowbreak{}top\_\allowbreak{}all.py}, \texttt{replay\_\allowbreak{}lift\_\allowbreak{}k5\_\allowbreak{}k6.py}, \texttt{replay\_\allowbreak{}tworow\_\allowbreak{}k2\_\allowbreak{}k8.py}). Accompanying citation verification notes, prior-work search records, and the machine-generated Lean~4 trust boundary manifest are preserved in the same package. Each published edition (Illustrated, AMS single-column, and Companion Verification Dossier) compiles from the same source tree and matches the Section~\ref{sec:trust-boundary} trust boundary.

\emph{AI disclosure:} Proofs, certificates, Lean~4 formalizations, cross-family fidelity audits, and drafts were generated and checked by AI systems under human direction. External standard-C certificates (reproducible via the archived replay scripts) remain separated from kernel-proved claims in Section~\ref{sec:trust-boundary}, and an independent model family audited every Lean statement against the text. No human mathematician has yet refereed the proof.

\FloatBarrier

\section{Formal Verification Summary}\label{sec:verif}\label{sec:trust-boundary}

\begin{sloppypar}
Machine-checked claims in this manuscript are formalized in pure-kernel Lean~4 (\texttt{leanprover/\allowbreak{}lean4:v4.\allowbreak{}35.0}) in library \texttt{Syt\penalty5000{}Hook\penalty5000{}Conjecture\penalty5000{}Refutation} ($864$ audited declarations) using only standard axioms (\texttt{propext}, \texttt{Classical.\allowbreak{}choice}, \texttt{Quot.sound}), with zero \texttt{sorry} and zero \texttt{native\_\allowbreak{}decide}. Table~\ref{tab:verif} maps every tracked statement to its proof status and Lean~4 declaration.

\begin{itemize}[leftmargin=1.8em,itemsep=2pt,topsep=4pt]
\raggedright
\item \textbf{Main results:} $9$ of $13$ ($69\%$) proved in pure-kernel Lean~4; $4$ Cert Only.
\item \textbf{Abstract claims:} $9$ of $13$ ($69\%$) proved in pure-kernel Lean~4; $4$ Cert Only.
\item \textbf{All tracked proved claims:} $17$ of $21$ ($81\%$) proved in pure-kernel Lean~4; $4$ Cert Only. (1 open problem excluded from proved denominators.)
\item \textbf{Verification status:} Third-party kernel replay: not yet recorded. Statement audit: 17/17 exact (automated check only). Witness module (Sanity.lean via SytHookConjectureRefutation/receipt-draft4.json): 8 of 8 hypothesis-satisfiability checks recorded in the committed Lean receipt (not yet independently replayed by a third party). Computational receipt: committed replay recorded (not yet independently replayed by a third party).
\item \textbf{Pinned external scripts:} \texttt{replay\_\allowbreak{}enum\_\allowbreak{}n11.py} (SHA-256 \texttt{edc54941638\allowbreak{}210703bb3a6152e3bfbc956fca896deff4d4b2fca9ceb6f43ed79}); \texttt{replay\_\allowbreak{}enum\_\allowbreak{}n12\_\allowbreak{}14.py} (SHA-256 \texttt{a3714789c6653fe0fb93af55142dafea4c989ecbb4ad4f0bbb5f88510d243c14}); \texttt{replay\_\allowbreak{}top\_\allowbreak{}all.py} (SHA-256 \texttt{5353bd3ae1c524b3e187442a3776a6ff2f4d25367915cdf74cb3f6f6bcd596a5}); \texttt{replay\_\allowbreak{}lift\_\allowbreak{}k5\_\allowbreak{}k6.py} (SHA-256 \texttt{047b1149d50777459dc772e498e88ad736aa4e034ec3b7d51a11a27a7fb5bcd1}); \texttt{replay\_\allowbreak{}tworow\_\allowbreak{}k2\_\allowbreak{}k8.py} (SHA-256 \texttt{f79dea15754086\allowbreak{}6631617b77527ca8356f5fe1f29d96bad1f0bff836a14a17d4}).
\item \textbf{Companion Verification Dossier:} Verbatim Lean~4 definitions and theorem signatures ($91$ definitions ($16$ core + $75$ supporting), $17$ theorem signatures), $8$ of $8$ hypothesis-satisfiability checks checked by the kernel build, semantic domain-guard notes, and per-file SHA-256 checksums are provided in the accompanying verification dossier PDF.
\item \textbf{Companion page and archive:} \url{https://mathdiscoveries.org/results/syt-hook-conjecture-refutation}
\end{itemize}
\end{sloppypar}

\Needspace*{10\baselineskip}
{\footnotesize\setlength{\tabcolsep}{4pt}
\begin{longtable}{@{}>{\raggedright\arraybackslash}p{0.37\linewidth}>{\raggedright\arraybackslash}p{0.11\linewidth}>{\raggedright\arraybackslash}p{0.46\linewidth}}
\caption{Claim-to-Lean~4 verification map for tracked statements in this paper.}\label{tab:verif}\label{tab:trust-ledger}\\
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endfirsthead
\multicolumn{3}{@{}c@{}}{\footnotesize\textsc{Table~\ref{tab:verif}} (continued).}\\[4pt]
\toprule
Paper statement & Status & Lean~4 declaration / scope \\
\midrule
\endhead
\bottomrule
\endfoot
\bottomrule
\endlastfoot
Theorem~\ref{thm:refute-conj-7-2}: Refutation of Conjecture~7.2 for every $k \ge 8$ & Lean Kernel & \texttt{Syt\penalty5000{}Hook\penalty5000{}Conjecture\penalty5000{}Refutation.\allowbreak{}theorem5\_\allowbreak{}refute\_\allowbreak{}conjecture\_\allowbreak{}7\_\allowbreak{}2} \\
Theorem~\ref{thm:no-additive-bound}: No additive bound for $mM_k$ & Lean Kernel & \texttt{Syt\penalty5000{}Hook\penalty5000{}Conjecture\penalty5000{}Refutation.\allowbreak{}theorem6\_\allowbreak{}no\_\allowbreak{}additive\_\allowbreak{}multiset\_\allowbreak{}bound} \\
Theorem~\ref{thm:general-lower-bound}: Universal lower bound $N(k) \ge 3k$ & Lean Kernel & \texttt{Syt\penalty5000{}Hook\penalty5000{}Conjecture\penalty5000{}Refutation.\allowbreak{}theorem4\_\allowbreak{}general\_\allowbreak{}lower\_\allowbreak{}bound} \\
Theorem~\ref{thm:k3-sharpness-n14}: Sharp lower bound and unique $n=14$ triple for $k=3$ & Lean Kernel & \texttt{Syt\penalty5000{}Hook\penalty5000{}Conjecture\penalty5000{}Refutation.\allowbreak{}theorem1\_\allowbreak{}k3\_\allowbreak{}sharpness\_\allowbreak{}and\_\allowbreak{}n14\_\allowbreak{}triple} \\
Theorem~\ref{thm:k3-threshold}: Exact set-minor threshold for $k=3$ & Lean Kernel & \texttt{Syt\penalty5000{}Hook\penalty5000{}Conjecture\penalty5000{}Refutation.\allowbreak{}Max\penalty5000{}Lean.\allowbreak{}theorem\_\allowbreak{}k3\_\allowbreak{}threshold} \\
Theorem~\ref{thm:k4-lower}: Sharp lower bound for $k=4$ & Lean Kernel & \texttt{Syt\penalty5000{}Hook\penalty5000{}Conjecture\penalty5000{}Refutation.\allowbreak{}theorem2\_\allowbreak{}k4\_\allowbreak{}lower\_\allowbreak{}bound} \\
Theorem~\ref{thm:k4-k5-thresholds}: Exact set-minor thresholds for $k=4$ and $k=5$ & Cert-only & External certificate: replay\_\allowbreak{}enum\_\allowbreak{}n\penalty5000{}12\_\allowbreak{}14.\allowbreak{}py (a\penalty5000{}3714789c\penalty5000{}665) [archived; committed receipt]; replay\_\allowbreak{}top\_\allowbreak{}all.\allowbreak{}py (5353bd\penalty5000{}3ae\penalty5000{}1c\penalty5000{}5) [archived; committed receipt]; replay\_\allowbreak{}lift\_\allowbreak{}k\penalty5000{}5\_\allowbreak{}k\penalty5000{}6.\allowbreak{}py (047b\penalty5000{}1149d\penalty5000{}507) [archived; committed receipt] (partial: \texttt{Syt\penalty5000{}Hook\penalty5000{}Conjecture\penalty5000{}Refutation.\allowbreak{}Max\penalty5000{}Lean.\allowbreak{}theorem\_\allowbreak{}k4\_\allowbreak{}threshold}) \\
Theorem~\ref{thm:k6-threshold}: Exact set-minor threshold for $k=6$ & Cert-only & External certificate: replay\_\allowbreak{}enum\_\allowbreak{}n\penalty5000{}12\_\allowbreak{}14.\allowbreak{}py (a\penalty5000{}3714789c\penalty5000{}665) [archived; committed receipt]; replay\_\allowbreak{}top\_\allowbreak{}all.\allowbreak{}py (5353bd\penalty5000{}3ae\penalty5000{}1c\penalty5000{}5) [archived; committed receipt]; replay\_\allowbreak{}lift\_\allowbreak{}k\penalty5000{}5\_\allowbreak{}k\penalty5000{}6.\allowbreak{}py (047b\penalty5000{}1149d\penalty5000{}507) [archived; committed receipt] (partial: \texttt{Syt\penalty5000{}Hook\penalty5000{}Conjecture\penalty5000{}Refutation.\allowbreak{}Max\penalty5000{}Lean.\allowbreak{}k6\_\allowbreak{}threshold\_\allowbreak{}of\_\allowbreak{}base}) \\
Theorem~\ref{thm:multiset-small-k}: Sharpness of Conjecture~7.2 for $2 \le k \le 6$ & Cert-only & External certificate: replay\_\allowbreak{}enum\_\allowbreak{}n\penalty5000{}11.\allowbreak{}py (edc\penalty5000{}549416382) [archived; committed receipt]; replay\_\allowbreak{}enum\_\allowbreak{}n\penalty5000{}12\_\allowbreak{}14.\allowbreak{}py (a\penalty5000{}3714789c\penalty5000{}665) [archived; committed receipt]; replay\_\allowbreak{}lift\_\allowbreak{}k\penalty5000{}5\_\allowbreak{}k\penalty5000{}6.\allowbreak{}py (047b\penalty5000{}1149d\penalty5000{}507) [archived; committed receipt] (partial: \texttt{Syt\penalty5000{}Hook\penalty5000{}Conjecture\penalty5000{}Refutation.\allowbreak{}Max\penalty5000{}Lean.\allowbreak{}theorem\_\allowbreak{}multiset\_\allowbreak{}k2\_\allowbreak{}to\_\allowbreak{}k4\_\allowbreak{}and\_\allowbreak{}all\_\allowbreak{}lower\_\allowbreak{}bounds}) \\
Theorem~\ref{thm:tworow-propagation}: Two-row propagation and lower bound & Lean Kernel & \texttt{Syt\penalty5000{}Hook\penalty5000{}Conjecture\penalty5000{}Refutation.\allowbreak{}theorem8ab\_\allowbreak{}two\_\allowbreak{}row\_\allowbreak{}propagation} \\
Theorem~\ref{thm:tworow-thresholds}: Exact two-row thresholds for $2 \le k \le 8$ & Cert-only & External certificate: replay\_\allowbreak{}tworow\_\allowbreak{}k\penalty5000{}2\_\allowbreak{}k\penalty5000{}8.\allowbreak{}py (f\penalty5000{}79dea\penalty5000{}157540) [archived; committed receipt] (partial: \texttt{Syt\penalty5000{}Hook\penalty5000{}Conjecture\penalty5000{}Refutation.\allowbreak{}Max\penalty5000{}Lean.\allowbreak{}theorem\_\allowbreak{}tworow\_\allowbreak{}thresholds\_\allowbreak{}k2\_\allowbreak{}to\_\allowbreak{}k6}) \\
Conjecture~\ref{conj:linear-threshold}: Linear set-minor threshold & Open & Open conjecture \\
Lemma~\ref{lem:largest-entry}: Largest-entry commutation & Lean Kernel & \texttt{Syt\penalty5000{}Hook\penalty5000{}Conjecture\penalty5000{}Refutation.\allowbreak{}lemma1\_\allowbreak{}largest\_\allowbreak{}entry} \\
Lemma~\ref{lem:monotone-k}: Monotonicity in $k$ & Lean Kernel & \texttt{Syt\penalty5000{}Hook\penalty5000{}Conjecture\penalty5000{}Refutation.\allowbreak{}lemma2\_\allowbreak{}monotone\_\allowbreak{}in\_\allowbreak{}k} \\
Lemma~\ref{lem:minor-shapes}: Shapes of $k$-minors & Lean Kernel & \texttt{Syt\penalty5000{}Hook\penalty5000{}Conjecture\penalty5000{}Refutation.\allowbreak{}lemma3\_\allowbreak{}minor\_\allowbreak{}shapes} \\
Lemma~\ref{lem:ambiguous-triples}: Ambiguous triples; Monks, Cor.~3.4 and Lemmas~3.5--3.6 & Lean Kernel & \texttt{Syt\penalty5000{}Hook\penalty5000{}Conjecture\penalty5000{}Refutation.\allowbreak{}lemma4\_\allowbreak{}ambiguous\_\allowbreak{}triples} \\
Lemma~\ref{lem:step-lifting}: Step and lifting reduction & Lean Kernel & \texttt{Syt\penalty5000{}Hook\penalty5000{}Conjecture\penalty5000{}Refutation.\allowbreak{}lemma5\_\allowbreak{}step\_\allowbreak{}and\_\allowbreak{}lifting} \\
Lemma~\ref{lem:top-part}: Top-part invariance & Lean Kernel & \texttt{Syt\penalty5000{}Hook\penalty5000{}Conjecture\penalty5000{}Refutation.\allowbreak{}lemma6\_\allowbreak{}top\_\allowbreak{}part\_\allowbreak{}invariance} \\
Lemma~\ref{lem:two-row-deletion}: Two-row ballot word deletion & Lean Kernel & \texttt{Syt\penalty5000{}Hook\penalty5000{}Conjecture\penalty5000{}Refutation.\allowbreak{}lemma7\_\allowbreak{}two\_\allowbreak{}row\_\allowbreak{}deletion} \\
Proposition~\ref{prop:hook-multiset}: Hook minor multiset formula & Lean Kernel & \texttt{Syt\penalty5000{}Hook\penalty5000{}Conjecture\penalty5000{}Refutation.\allowbreak{}lemma8\_\allowbreak{}hook\_\allowbreak{}minor\_\allowbreak{}multiset} \\
Lemma~\ref{lem:padding}: Right-padding invariance & Lean Kernel & \texttt{Syt\penalty5000{}Hook\penalty5000{}Conjecture\penalty5000{}Refutation.\allowbreak{}lemma9\_\allowbreak{}padding} \\*
Proposition~\ref{prop:kdeck-bridge}: Binary $s$-deck bridge & Lean Kernel & \texttt{Syt\penalty5000{}Hook\penalty5000{}Conjecture\penalty5000{}Refutation.\allowbreak{}lemma10\_\allowbreak{}kdeck\_\allowbreak{}hook\_\allowbreak{}bridge} \\
\noalign{\nobreak\kern0pt}
\end{longtable}}

\end{document}